\documentclass[11pt]{article}
\usepackage[a4paper,left=26mm,right=26mm,top=23mm,bottom=24mm]{geometry}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amssymb,amsfonts,mathtools,amsthm}
\usepackage{txfonts}
\usepackage{microtype,needspace,enumitem}
\usepackage{fancyhdr}
\newcommand{\runningtitle}{Past incompleteness and strong curvature in \(T^2\)-symmetric vacuum spacetimes}
\usepackage[numbers,sort&compress]{natbib}
\usepackage{url}
\usepackage[hidelinks,hypertexnames=false]{hyperref}
\hypersetup{bookmarksnumbered=true,
  pdfauthor={Yangcheng Li},
  pdfsubject={Mathematical relativity. 16 December 2026},
  pdftitle={Past Geodesic Incompleteness and Strong Curvature Singularities in T2-Symmetric Vacuum Spacetimes},
  pdfkeywords={geodesic incompleteness, affine length, torus symmetry, Tipler strength, null Jacobi fields}}
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}

\theoremstyle{remark}

\newcommand{\dd}{\mathrm d}
\newcommand{\Ric}{\operatorname{Ric}}
\newcommand{\tr}{\operatorname{tr}}
\allowdisplaybreaks[2]
\begin{document}
\title{Past Geodesic Incompleteness and Strong Curvature\\Singularities
in \(T^2\)-Symmetric Vacuum Spacetimes}
\author{Yangcheng Li\thanks{Email: \texttt{liyc@m.scnu.edu.cn}.}\\[3pt]
\small School of Mathematical Sciences, South China Normal University\\
\small Guangzhou 510631, Guangdong, China}
\date{\small 16 December 2026}
\maketitle
\begin{abstract}
We prove that every past-inextendible causal geodesic has finite affine length in a smooth vacuum spacetime with free spacelike \(T^2\) orbits, compact areal Cauchy slices and orbit area \(R\) decreasing to zero. For a null geodesic carrying nonzero orbit momentum, reduction along a suitable circle gives a timelike curve of constant speed. A focusing bound on the quotient controls its length. For horizontal null geodesics, whose orbit momenta both vanish, the orbit area itself gives the focusing estimate. In the presence of nonzero twist we obtain a uniform bound of order \(R^2\) for the remaining affine length whenever the momentum in the kernel of the twist functional is nonzero. A constraint identity gives the same area dependence for a weighted length of arbitrary causal curves, even when the kernel generates a dense subgroup of the torus. Kasner examples show that the exponent is optimal. For nonzero twist we prove that almost every horizontal null ray of either sign ends at a Tipler strong curvature singularity, with no genericity hypothesis on the data. We express screen Jacobi area by a hyperbolic distance integral and characterize failure of crushing by a finite squared defect. An exact Jacobian identity transfers this measure problem to fixed spatial labels. Local energy estimates and a rigidity argument at the critical velocity then exclude a positive-measure exceptional family.
\end{abstract}
\noindent\textbf{Keywords:} Causal geodesics, affine length, torus symmetry, vacuum Einstein equations, Tipler strength, Jacobi fields.

\noindent\textbf{2020 Mathematics Subject Classification:} 83C75, 83C05, 53C50.

\section{Introduction}
A uniform bound on past proper time from an expanding Cauchy surface controls every past timelike geodesic. Its direct application to a null geodesic gives no information on the affine parameter. For torus symmetry the two conserved momenta separate this problem into two cases. An orbit momentum can supply a timelike speed on a lower-dimensional spacetime. When both momenta vanish, the symmetry orbits supply a screen for null focusing.

\paragraph{Setting.}
Let \((M,g)\) be a connected smooth time-oriented vacuum spacetime of signature \((-+++)\) with zero cosmological constant and a free isometric \(T^2\) action with spacelike orbits. Fix an oriented lattice basis \(K_1,K_2\) with parameters of period one, and write
\[
 R=\sqrt{\det(g(K_i,K_j))_{i,j=1,2}} .
\]
Assume that \(R\) is a temporal coordinate increasing to the future, with range \((0,R_+)\), \(R_+\le\infty\), and compact Cauchy levels \(\Sigma_r=\{R=r\}\) of topology \(T^3\). We use the associated product foliation, with compact closed slabs between interior levels. We call this the areal setting. By Berger, Chru\'sciel, Isenberg and Moncrief \cite{bcim} and Isenberg and Weaver \cite[Theorem~1]{iw}, it includes the maximal globally hyperbolic developments of smooth periodic \(T^2\)-symmetric vacuum data on \(T^3\) with nonzero twist and free spacelike orbits, excluding flat Kasner. In that application \(R_+=\infty\).

\begin{theorem}[Past affine incompleteness]\label{thm:main}
In the areal setting every past-inextendible causal geodesic has \(R\to0\) and finite past affine length. The assertion includes both horizontal null directions and all values of the two conserved orbit momenta. It requires no twist assumption once the areal hypotheses hold.
\end{theorem}

Here a geodesic is nonconstant. Write \(V=\dd\gamma/\dd\lambda\) with affine parameter increasing to the past, using proper time for timelike geodesics. Denote its remaining duration from \(\Sigma_r\) by \(\Delta\lambda(r)\) whenever it meets that slice. For any constant torus generator \(Z\), put \(J_Z=g(Z,V)\). This is constant by the Killing equation.

To state the quantitative result, choose an orientation and define the twist functional on the real Lie algebra by
\begin{equation}\label{eq:twist}
 \tau(Z)=\varepsilon_{\mu\nu\rho\sigma}K_1^\mu K_2^\nu\nabla^\rho Z^\sigma .
\end{equation}
It is constant on spacetime. Indeed the twist one-form \( *(Z^\flat\wedge\dd Z^\flat)\) of a Killing field is closed in vacuum \cite{geroch}. For either basis generator its twist form is invariant under the other field. Cartan's formula gives constancy of their contraction, which agrees up to sign with the corresponding entry in \eqref{eq:twist}. Linearity then suffices.

When \(\tau\ne0\), choose a constant real basis \(X,Y\) of determinant one relative to \(K_1,K_2\) with \(\tau(X)=0\) and write \(\kappa=\tau(Y)\ne0\). Thus \(X\wedge Y=K_1\wedge K_2\). The line spanned by \(X\) is the twist kernel. No rationality is imposed on this line.

\begin{theorem}[Quadratic bound and optimal exponent]\label{thm:rate}
Suppose \(\tau\ne0\). Every piecewise smooth past-directed causal curve from \(\Sigma_r\) satisfies
\begin{equation}\label{eq:weighted}
 \int_\gamma \sqrt{g(X,\dot\gamma)^2+g(X,X)[-g(\dot\gamma,\dot\gamma)]}\,\dd t
 \le \frac{2r^2}{|\kappa|},
\end{equation}
where the dot denotes the derivative in any increasing parameter \(t\). In particular, for a causal geodesic with \(J_X\ne0\),
\begin{equation}\label{eq:rate}
 \boxed{\displaystyle\Delta\lambda(r)\le\frac{2r^2}{|\kappa J_X|}.}
\end{equation}
For each \(\delta>0\) there is a nonflat vacuum example with \(\kappa J_X\ne0\) for which \(\Delta\lambda(r)/r^{2+\delta}\to\infty\). There are also examples with \(J_X=0\) for which \(\Delta\lambda(r)/r^2\to\infty\), both with \(J_Y\ne0\) and with \(J_Y=0\).
\end{theorem}

The bound is invariant under \(X\mapsto cX,\ Y\mapsto c^{-1}Y+dX\) for \(c\ne0\), since \(\kappa J_X\) is unchanged. Affine rescaling multiplies the two sides of \eqref{eq:rate} by the same factor. At a fixed event with fixed energy relative to a unit normal, the excluded null directions \(J_X=0\) form a great circle. Theorem~\ref{thm:main} applies on that circle as well.

\paragraph{Strong curvature.}
For a null tangent \(V\) the screen is the Euclidean quotient \(V^\perp/\langle V\rangle\). We say that the endpoint is \emph{Tipler strong} if every pair of screen Jacobi fields vanishing at a common finite parameter with independent initial screen derivatives has area tending to zero at the endpoint \cite{tiplerstrong,clarkekrolak}. In our setting all these areas have limits, so a lower-limit formulation gives the same test. We use \emph{weak} for failure of this test. Horizontal means that both orbit momenta vanish.

Set \(s=\log(R_*/R)\) from a fixed finite slice of area \(R_*\). In the basis \(X,Y\) let \(G\) be the orbit Gram matrix. Write
\[
 G/R=\begin{pmatrix}e^P&e^P A\\e^P A&e^{-P}+e^P A^2\end{pmatrix}.
\]

\begin{theorem}[Individual horizontal rays]\label{thm:individual}
Assume nonzero twist and the smooth periodic vacuum areal equations on the entire past cylinder of Section~\ref{sec:fields}. Along any horizontal null geodesic, with prime denoting total differentiation with respect to \(s\), the endpoint is Tipler strong if and only if
\begin{equation}\label{eq:introcriterion}
 \int_0^\infty \big[(P'+1)^2+e^{2P}(A')^2\big]\,\dd s=\infty .
\end{equation}
In the finite case every such Jacobi area has a strictly positive finite limit. In either case the norm of the screen tidal operator has divergent affine integral.
\end{theorem}

\begin{theorem}[Almost-everywhere horizontal strength]\label{thm:ae}
Assume nonzero twist and the smooth periodic vacuum areal equations on the entire past cylinder of Section~\ref{sec:fields}. On any fixed finite areal slice, for Lebesgue-almost every initial quotient label, both past horizontal null directions give Tipler strong endpoints. The set where both are strong is a dense \(G_\delta\) of full measure. This holds for each solution in the stated class.
\end{theorem}

Torus translations make the choice of the initial orbit point irrelevant. The measure is on the initial quotient circle. The two horizontal directions form a set of zero angular measure at each event. We neither assert strength in every direction nor prove that an exceptional horizontal ray exists.

\paragraph{Prior work and scope.}
Hawking's singularity theorem and the timelike and null focusing equations provide the length comparisons used here \cite{hawking,he,ray,wald}. Geroch's reduction of vacuum gravity by a Killing field \cite{geroch} and its spacelike formulation \cite{dain} provide the quotient curvature identity. The relation between conserved fiber momentum, projected geodesics and conformal changes of proper time has also been studied in Kaluza--Klein theory \cite{minguzzi}. Here the same conformal factor gives both timelike convergence and a constant projected speed for null geodesics with nonzero fiber momentum.

In torus symmetry the global areal foliation and its range are separate inputs \cite{bcim,iw}. Chru\'sciel, Isenberg and Moncrief \cite[Section~3]{cim} discussed timelike and null incompleteness for polarized Gowdy models. Ringstr\"om \cite{gowdy} proved strong cosmic censorship for generic \(T^3\)-Gowdy data. These Gowdy models have zero twist. Ames, Beyer, Isenberg and Oliynyk \cite[Section~5]{abio} describe Kasner solutions with twist arising from a change of spatial directions. We use such solutions to test powers of the orbit area. For related questions about affine completeness in the spatially homogeneous Bianchi~I class, see Zhou and Zhang \cite{zhou}.

Our argument combines a length comparison for all projected curves with an estimate for the expansion of the reduced slices. The latter follows from the vacuum constraint and the orbit geometry. We also check that the exponent in \eqref{eq:rate} is optimal over the class. We do not claim an optimal numerical coefficient. The strength statements require additional arguments. Sections~\ref{sec:fields}--\ref{sec:single} pass from the area of a Jacobi pair to a scalar integral. Sections~\ref{sec:transport}--\ref{sec:rigidity} treat its exceptional set. In particular, \eqref{eq:weighted-transport} converts the exceptional-set question to one at fixed spatial labels without constructing a terminal map of the quotient circle.

\section{Expansion on an areal slice}\label{sec:expansion}
Let \(n\) be the future unit normal, \(\chi(A,B)=g(\nabla_A n,B)\) for tangent vectors, \(h=\tr\chi\), and \(k=n(\log R)>0\). For any nonzero constant torus generator \(Z\), put
\[
 b_Z=\sqrt{g(Z,Z)},\qquad f_Z=Z/b_Z,\qquad
 H_Z=\frac{h+\chi(f_Z,f_Z)}{b_Z}.
\]
The normal is invariant under the torus action. Thus \([n,Z]=0\) and \(n(\log b_Z)=\chi(f_Z,f_Z)\). Differentiating the determinant of the orbit metric likewise gives \(\tr_{\rm orb}\chi=k\).

\begin{lemma}[Slice curvature]\label{lem:scalar}
The intrinsic scalar curvature \(\mathcal S\) of every areal slice is nonpositive.
\end{lemma}
\begin{proof}
Locally on the slice, follow an arclength curve perpendicular to the orbits and translate it by the group. In the resulting coordinates the spatial metric has the form
\[
 \dd l^2+G_{AB}(l)\,\dd x^A\dd x^B,\qquad \det G=r^2 .
\]
The orbits are flat and have shape operator \(D=\tfrac12G^{-1}\partial_lG\) for the unit normal \(e=\partial_l\). Their mean curvature \(\tr D\) vanishes identically. The normal Riccati identity gives \(\Ric_{\Sigma_r}(e,e)=-\partial_l\tr D-\tr(D^2)\). The contracted Gauss equation yields
\[
 \mathcal S= -2\partial_l\tr D-(\tr D)^2-\tr(D^2)=-\tr(D^2)\le0 .
\]
Here \(D\) is self-adjoint for the positive orbit metric. The calculation needs no global section orthogonal to the orbits.
\end{proof}

\begin{lemma}[Expansion identity]\label{lem:identity}
Complete \(f_1=f_Z\) to an orthonormal orbit frame \(f_1,f_2\), and let \(e\) be the unit vector in the slice orthogonal to the orbits. Write
\[
 a=\chi(f_1,f_1),\quad d=\chi(f_1,f_2),\quad
 v_i=\chi(e,f_i),\quad |v|^2=v_1^2+v_2^2 .
\]
Then \(h>0\) and
\begin{equation}\label{eq:sum}
 b_Z H_Z=k+\frac{a^2+d^2+|v|^2-\mathcal S/2}{k}>0 .
\end{equation}
If \(\tau\ne0\), the kernel generator satisfies
\begin{equation}\label{eq:lower}
 H_X\ge \frac{|\kappa|}{R^2}.
\end{equation}
\end{lemma}
\begin{proof}
Put \(m=\chi(e,e)\). The Hamiltonian constraint \(\mathcal S+h^2-|\chi|^2=0\) reads
\[
 0=\mathcal S+(m+k)^2-m^2-a^2-(k-a)^2-2d^2-2|v|^2 .
\]
Solving for \(h+a=m+k+a\) gives \eqref{eq:sum}. Subtracting \(a\) and completing the square gives \(h\ge 3k/4>0\).

For the twist computation, use \(f_1=X/b_X\) and choose the sign of \(f_2\) so that \(X\wedge Y=R f_1\wedge f_2\). For any constant generator \(Z\), the two complementary indices in \eqref{eq:twist} are \(n,e\). Antisymmetry of the Killing derivative and \(\nabla_n Z=\nabla_Z n\) give
\begin{equation}\label{eq:mixed}
 |\tau(Z)|=2R|g(\nabla_n Z,e)|=2R|\chi(e,Z)|.
\end{equation}
In particular \(v_1=0\). The \(f_2\) component of \(Y\) is \(R/b_X\), whence
\[
 |v|=|v_2|=\frac{|\kappa| b_X}{2R^2}.
\]
By Lemma~\ref{lem:scalar} the right side of \eqref{eq:sum} is at least \(k+|v|^2/k\ge2|v|\). Division by \(b_X\) proves \eqref{eq:lower}.
\end{proof}

\section{A length comparison in each torus direction}
We recall the form of the focusing argument needed below. If a smooth globally hyperbolic spacetime with timelike convergence has a compact spacelike Cauchy slice with future expansion at least \(H_0>0\), then every past causal curve from it has length at most \(m/H_0\), where \(m\) is the spatial dimension \cite[Chapter~8]{he}. Indeed, for a segment of positive length the endpoint has positive Lorentzian distance from the slice. A maximizer exists by global hyperbolicity and compactness, starts normally and has no focal point before its endpoint. The past normal expansion starts at most at \(-H_0\) and satisfies \(\dot\Theta\le-\Theta^2/m\) until a focal point. Thus the maximizer has length at most \(m/H_0\). This comparison covers arbitrary causal segments, including those of zero length.

\begin{proposition}[Circle reduction and length]\label{prop:length}
For \(H_{Z,\min}(r)=\min_{\Sigma_r}H_Z>0\), every piecewise smooth past-directed causal curve from \(\Sigma_r\) satisfies
\begin{equation}\label{eq:length}
 \int_\gamma\sqrt{g(Z,\dot\gamma)^2+b_Z^2[-g(\dot\gamma,\dot\gamma)]}\,\dd t
 \le \frac{2}{H_{Z,\min}(r)} .
\end{equation}
This holds for every nonzero real torus generator \(Z\).
\end{proposition}
\begin{proof}
First let the line of \(Z\) generate a circle. Divide by the circle subgroup itself, which acts freely and properly. On the smooth three-dimensional quotient with projection \(\pi\) use the two metrics
\[
 \pi^*q=g-b_Z^{-2}Z^\flat\otimes Z^\flat,\qquad
 \bar g=b_Z^2 q .
\]
The projected slices are compact spacelike Cauchy surfaces for both metrics. In fact the invariant temporal function \(R\) descends with timelike gradient. Flowing along the normalized gradient with derivative of \(R\) equal to one identifies each compact slab with a product, also on the quotient. The speed of a causal curve parametrized by \(R\) in a fixed spatial reference metric is bounded on that slab, by smoothness and compactness. An interior limiting value of \(R\) would therefore give an endpoint and allow continuation. This proves the Cauchy property and global hyperbolicity.

\paragraph{Timelike convergence.}
For precision about the conformal factor, put \(b=b_Z\) and let \(\omega=*(Z^\flat\wedge\dd Z^\flat)\). This closed horizontal invariant form descends to the quotient. In the unrescaled metric \(q\) the spacelike Killing reduction \cite{geroch,dain} gives
\begin{align*}
 \Ric(q)&=b^{-1}\nabla_q^2 b+
 \tfrac12 b^{-4}\big(\omega\otimes\omega-q^{-1}(\omega,\omega)q\big),\\
 \Box_q b&=-\tfrac12 b^{-3}q^{-1}(\omega,\omega),
\end{align*}
where \(\Box_q=\tr_q\nabla_q^2\). Here \(b\) denotes the norm as in \cite[eqs.~(15)--(20)]{dain}. These are local identities, so a local potential for \(\omega\) suffices. In three dimensions the conformal change adds
\(-b^{-1}\nabla_q^2 b+2b^{-2}\dd b\otimes\dd b-b^{-1}(\Box_q b)q\)
to the Ricci tensor. Hence
\begin{equation}\label{eq:ricci}
 \Ric(\bar g)=2\dd\log b\otimes\dd\log b+\tfrac12 b^{-4}\omega\otimes\omega .
\end{equation}
Both terms are nonnegative on a repeated vector, regardless of the causal character of \(\omega\).

\paragraph{Expansion and length.}
The \(q\)-unit normal is \(\pi_*n\). Tracing the normal Lie derivative of the metric on the two horizontal spatial directions gives the \(q\)-expansion \(h-n(\log b)\). The conformal rescaling multiplies the induced two-dimensional area density by \(b^2\) and the unit normal by \(b^{-1}\). The resulting expansion is therefore
\[
 b^{-1}\big(h-n(\log b)+2n(\log b)\big)=H_Z .
\]
This invariant function has the same minimum on the slice and its quotient. A past causal vector projects to a past causal vector, since \(Z\) is spacelike and the time orientation is induced by \(R\). Its squared speed in the length integral is
\begin{equation}\label{eq:speed}
 -\bar g(\pi_*\dot\gamma,\pi_*\dot\gamma)
   =g(Z,\dot\gamma)^2+b^2[-g(\dot\gamma,\dot\gamma)] .
\end{equation}
Applying the length comparison with \(m=2\) proves \eqref{eq:length} on every finite segment. The projection need not satisfy a geodesic equation.

\paragraph{Real directions.}
Approximate \(Z\) by nonzero real multiples of lattice vectors \(Z_j\). Their normalizations need not be primitive. On the fixed compact slice \(b_Z\) has a positive minimum, so \(H_{Z_j}\to H_Z\) uniformly and the minima converge. On any compact parameter segment the integrands converge with an integrable bound, by piecewise smoothness. First pass to the limit on that segment, then exhaust the curve by segments. In particular we never take a quotient by a dense subgroup.
\end{proof}

Combining \eqref{eq:length} with \eqref{eq:lower} proves \eqref{eq:weighted}. It bounds both \(\int_\gamma |X^\flat(\dot\gamma)|\,\dd t\) and, for timelike curves, \(\int_\gamma b_X\,\dd\tau_{\rm prop}\), where \(\tau_{\rm prop}\) denotes proper time. The first integral need not equal the variation of any chosen angular coordinate.

\section{The geodesic cases}
\begin{lemma}[Continuation on compact slabs]\label{lem:slab}
A past-inextendible causal geodesic has \(R\to0\).
\end{lemma}
\begin{proof}
Suppose a past tail stays in a compact interior slab. Let \(E=g(n,V)>0\), so \(V=E(-n+w)\), \(w\perp n\), \(|w|\le1\). The affine equation gives
\[
 \frac{\dd E}{\dd\lambda}=g(\nabla_V n,V),\qquad
 \frac{\dd R}{\dd\lambda}=-E\,n(R).
\]
On the slab the first right side has absolute value at most \(C E^2\), while \(n(R)\) has a positive lower bound. Thus \(|\dd\log E/\dd R|\le C'\), and \(E\) stays between two positive constants. The affine duration in the slab is finite and the velocity remains in a compact subset of the tangent bundle. Smooth geodesic continuation rules out a past endpoint there. Monotonicity proves the assertion.
\end{proof}

\begin{lemma}[Horizontal null rays]\label{lem:horizontal}
If \(J_{K_1}=J_{K_2}=0\) on a null geodesic, its remaining affine length from \(\Sigma_r\) satisfies
\begin{equation}\label{eq:horizontal}
 \Delta\lambda(r)\le\frac{2r}{-V(R)|_{\Sigma_r}} .
\end{equation}
\end{lemma}
\begin{proof}
The tangent lies in the Lorentzian two-plane orthogonal to the orbits. Near the ray choose the invariant horizontal null direction with the prescribed sign. An invariant nonzero field \(L\) in this direction is pregeodesic: \(\nabla_L L\) is orthogonal to \(L\) by nullity and to each \(K_i\) by the Killing equation and \(g(L,K_i)=0\). These conditions leave only the line of \(L\). Rescale by an invariant function solving the affine transport equation along \(L\), with the value chosen to match \(V\) at a point. We continue to write \(L\) for the affine field. This construction is local along any finite segment.

The orbits give a spacelike screen with basis \(K_1,K_2\). Since \([L,K_i]=0\), its expansion is \(\Theta=L(\log R)\). The optical form is symmetric since \(g(\nabla_{K_i}L,K_j)=-g(L,\nabla_{K_i}K_j)\) and the \(K_i\) commute. Hence the vacuum null Raychaudhuri equation \cite[Chapter~9]{wald} yields on the ray
\[
 \Theta=\frac{V(R)}{R}<0,\qquad
 \frac{\dd\Theta}{\dd\lambda}=-\tfrac12\Theta^2-|\sigma|^2 ,
\]
where \(\sigma\) is the trace-free screen deformation. The scalar \(\Theta=V(\log R)\) is smooth on every finite interior segment, even when different local extensions of the affine field are used. Integrating \((1/\Theta)'\ge1/2\) while \(1/\Theta<0\) bounds every such duration by \(-2/\Theta_{\rm initial}\). This proves \eqref{eq:horizontal} without a global assumption on a null exponential map.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main} and the affine estimate in Theorem~\ref{thm:rate}]
Lemma~\ref{lem:slab} gives the limiting area. For a timelike geodesic the four-dimensional length comparison gives \(\Delta\lambda(r)\le 3/\min_{\Sigma_r}h\) in proper time, using Lemma~\ref{lem:identity} and vacuum. For any causal geodesic with \(J_Z\ne0\), Proposition~\ref{prop:length} bounds every affine duration from the slice by
\begin{equation}\label{eq:other}
 \Delta\lambda(r)\le\frac{2}{|J_Z|H_{Z,\min}(r)} .
\end{equation}
Indeed the integrand is at least \(|J_Z|\). For a null geodesic and a circle direction it equals the constant speed of the timelike projection. A nonhorizontal null geodesic has nonzero momentum for at least one lattice generator. Lemma~\ref{lem:horizontal} covers the remaining null geodesics. Finally use \eqref{eq:lower} in \eqref{eq:other} with \(Z=X\) to obtain \eqref{eq:rate}.
\end{proof}

\paragraph{Equality in the horizontal bound.}
Consider \(-\dd t^2+t^{4/3}(\dd x^2+\dd y^2)+t^{-2/3}\dd z^2\) with unit periods and orbits generated by \(\partial_x,\partial_y\). Here \(R=t^{4/3}\). On a past null geodesic with unit covariant \(z\)-momentum and zero orbit momenta, \(\dot t=-t^{1/3}\). Hence
\[
 \Delta\lambda=\tfrac32 t^{2/3}=\frac{2R}{-V(R)} .
\]
Thus the factor two in \eqref{eq:horizontal} is attained in the twist-free class. This example also illustrates why a quadratic area estimate cannot hold for every horizontal ray under the hypotheses of Theorem~\ref{thm:main}.

\section{Kasner tests and the power of the area}
Consider the Kasner metric on \((0,\infty)\times T^3\),
\begin{equation}\label{eq:kasner}
 g=-\dd t^2+t^{2p}\dd x^2+t^{2q}\dd y^2+t^{2w}\dd z^2,
 \qquad p+q+w=p^2+q^2+w^2=1 .
\end{equation}
We use unit spatial periods, \(p<q\), and nonflat exponents. The Kasner relations give vacuum. The \(t\)-slices are compact Cauchy surfaces. As in the homogeneous changes of symmetry directions discussed in \cite[Section~5]{abio}, take
\[
 X=\partial_z,\qquad Y=\partial_x+\partial_y .
\]
These generate a free torus action: the corresponding lattice vectors extend to an integral basis by adjoining \(\partial_x\). Direct calculation gives
\begin{equation}\label{eq:kasner-twist}
 R^2=t^{2(1-q)}(1+t^{2(q-p)}),\qquad
 \tau(X)=0,\qquad |\kappa|=2(q-p).
\end{equation}
Indeed \(X^\flat\wedge Y^\flat\wedge\dd X^\flat=0\), while the absolute coordinate coefficient of \(X^\flat\wedge Y^\flat\wedge\dd Y^\flat\) is \(2(q-p)t^{2(p+q+w)-1}=2(q-p)t\). The volume density is \(t\). The area increases strictly from zero to infinity, since \(p,q<1\).

\begin{proof}[Proof of the exponent assertions in Theorem~\ref{thm:rate}]
Take the past null geodesic with spatial covariant momenta \((0,0,1)\). Translation invariance gives constant momenta and the null condition gives \(\dd t/\dd\lambda=-t^{-w}\). Thus \(J_X=1\) and
\[
 \Delta\lambda(R(t))=\frac{t^{1+w}}{1+w},\qquad
 \lim_{t\downarrow0}\frac{\log\Delta\lambda(R(t))}{\log R(t)}
 =\frac{1+w}{1-q}=2+\frac{q-p}{1-q}.
\]
For \(u>1\), set
\[
 (p,q,w)=\frac{1}{1+u+u^2}\big(-u,1+u,u(1+u)\big).
\]
The excess over two equals \((1+2u)/u^2\). Given \(\delta>0\), first fix \(u\) so large that this excess is smaller than \(\delta\), then let \(t\downarrow0\). The ratio to \(R^{2+\delta}\) diverges even if the proposed constant may depend on this spacetime and this geodesic.

Next take \(u=2\), so \((p,q,w)=(-2,3,6)/7\), and spatial covariant momenta \((1,0,0)\). Now \(J_X=0\), \(J_Y=1\), and
\[
 \Delta\lambda(R(t))=\frac{7}{5}t^{5/7},\qquad
 R(t)^2=t^{8/7}(1+t^{10/7}).
\]
The ratio to \(R^2\) diverges. This gives the case \(J_Y\ne0\).
\par\smallskip\noindent\emph{A horizontal example with nonzero twist.}
One can also violate the quadratic estimate with both momenta zero. Take \((p,q,w)=(-3,4,12)/13\), corresponding to \(u=3\), and covariant momenta \((1,-1,0)\). Then \(J_X=J_Y=0\) and
\[
 \Delta\lambda(R(t))=\int_0^t\frac{s^{4/13}}{\sqrt{1+s^{14/13}}}\,\dd s
 \sim \tfrac{13}{17}t^{17/13},
 \qquad R^2\sim t^{18/13}.
\]
The integral asymptotic follows by bounding its denominator between \(1\) and \(\sqrt{1+t^{14/13}}\).

\end{proof}

\paragraph{An irrational kernel.}
The same local calculation has a compact realization with nonclosed kernel orbits. On the spatial universal cover take the lattice generated by \(X+\xi Y,Y,\partial_x\) for irrational \(\xi\). These three independent translations preserve \eqref{eq:kasner}. The first two form a lattice basis for the acting torus. Their wedge is \(X\wedge Y\), but \(X\) has components \((1,-\xi)\) in this basis. Its orbits are dense in each symmetry torus. The areal slices and all the geodesic computations above descend to this quotient. In particular the approximation step in Proposition~\ref{prop:length} is relevant even in homogeneous vacuum examples.

\paragraph{What the examples say about the coefficient.}
For the \(z\)-directed ray, at \(t=1\) the quantity \(|\kappa J_X|\Delta\lambda/R^2\) equals \((q-p)/(1+w)\). Since \((q-p)^2=1+2w-3w^2\), one can take \(w\downarrow0\) through positive values and choose the two ordered roots \(p,q\) of the Kasner relations. The ratio tends to one. Thus a universal coefficient replacing \(2\) in \eqref{eq:rate} must be at least one. The optimal coefficient is left open. For every fixed member of the \(u\)-family the \(z\)-ray satisfies \(\Delta\lambda/R^2\to0\). The obstruction to a larger power comes from the dependence of the decay exponent on \(u\).

\paragraph{Affine duration and metric extension.}
Even an exact affine estimate need not detect an extension. To see this, take the product of the classical Misner example \cite{misner} with a flat two-torus. On the metric \(-\dd t^2+t^2\dd x^2+\dd y^2+\dd z^2\) with periodic spatial variables and generators \(\partial_x,\partial_y\), the area is \(R=t\). The change of variables \(s=t^2/2,\ \psi=x-\log t\) gives
\[
 g=2\dd s\,\dd\psi+2s\,\dd\psi^2+\dd y^2+\dd z^2 .
\]
This extends smoothly through \(s=0\) with periodic \(\psi\), although Theorem~\ref{thm:main} applies to \(s>0\). The chosen torus action has zero twist. The example separates the conclusion about affine length from regularity at an extension boundary.

\section{The areal equations and two null families}\label{sec:fields}
We now fix \(\kappa\ne0\). Use the standard areal form of \cite{bcim,iw}, on \(0<R\le R_*\), with \(\theta\in\mathbb R/\mathbb Z\) and orbit coordinates adapted to \(X,Y\):
\begin{align*}
 g={}&e^{2(\nu-U)}(-\alpha\,\dd R^2+\dd\theta^2)\\
 &+e^{2U}[\dd x_o+A\dd y_o+(G_1+AG_2)\dd\theta]^2
       +R^2e^{-2U}(\dd y_o+G_2\dd\theta)^2 .
\end{align*}
The coefficients are smooth and periodic in \(\theta\), with \(\alpha>0\). The orbit coordinates can be used on the covering space with the transformed lattice. The base coordinate is transported by the normal flow with zero base shift. Throughout the remainder \(x\) denotes a fixed base label and \(\theta\) a variable base point. Write
\[
 P=2U-\log R,\quad
 C=R\sqrt\alpha,\quad \mu=\alpha^{-1/2},\quad \rho=C^{-1}=\mu/R,\quad
 D=C\partial_\theta,\quad
 T=\frac{\kappa^2\alpha e^{2\nu}}{4R^2}>0 .
\]
The following lower-case letters now denote field components:
\[
 u=P_s-1,\quad y=DP,\quad k=e^P A_s,\quad z=e^P DA,
 \qquad W=\tfrac14(u^2+y^2+k^2+z^2).
\]
In particular \(k\) in this part is unrelated to the slice expansion in Section~\ref{sec:expansion}. The evolution and constraint equations are
\begin{align}
 u_s-Dy&=2Tu+k^2-z^2, &y_s-Du&=(2T-1)y,\label{eq:long}\\
 k_s-Dz&=(2T-1-u)k+yz, &z_s-Dk&=(2T+u)z-yk,\label{eq:trans}\\
 T_s&=2T(1+T-W), &DT&=-T(uy+kz),\label{eq:scal}\\
 C_s&=(2T-1)C, &\mu_s&=-2T\mu.\label{eq:scale}
\end{align}
For clarity, under \(\partial_s=-R\partial_R\), equations (6)--(10) of \cite{iw} give, for \(\beta=\nu+\frac12\log\alpha\),
\[
 (\log\alpha)_s=4T,\qquad \beta_s=T-W,\qquad D\beta=-\tfrac12(uy+kz),
\]
\[
 P_{ss}-D^2P=2T(P_s-1)+e^{2P}(A_s^2-(DA)^2),\quad
 A_{ss}-D^2A=(2T-2P_s)A_s+2(DP)DA .
\]
Here the twist in the second generator can differ in sign from that in \cite{iw}, but only its square occurs. The product rule and \([\partial_s,D]=(2T-1)D\) give the displayed first-order system.

\paragraph{Directions and defects.}
A horizontal null ray of sign \(\epsilon=\pm1\) projects to
\[
 \partial_s\Theta_\epsilon(s,a)=\epsilon C(s,\Theta_\epsilon(s,a)),\qquad
 \Theta_\epsilon(0,a)=a .
\]
Indeed the two orbit one-forms in the metric vanish on its tangent. At every finite time this is a smooth circle diffeomorphism. Put
\[
 \mathcal J_\epsilon=\partial_a\Theta_\epsilon>0,\quad
 m_\epsilon=(\mu\circ\Theta_\epsilon)\mathcal J_\epsilon,\quad
 r_\epsilon=u+\epsilon y,\quad h_\epsilon=k+\epsilon z,\quad
 W_\epsilon=(r_\epsilon^2+h_\epsilon^2)/4 .
\]
Composition with \(\Theta_\epsilon\) always retains the same time coordinate. Define
\begin{align*}
 Z_\epsilon&=(r_\epsilon+2,h_\epsilon)^{\mathsf T},\qquad E_\epsilon=|Z_\epsilon|^2,\\
 E_0&=(u+2)^2+y^2+k^2+z^2=\tfrac12(E_++E_-).
\end{align*}
On the ray \(P'=1+r_\epsilon,\ e^P A'=h_\epsilon\), so \(E_\epsilon\) is precisely the integrand in \eqref{eq:introcriterion}. The subscript zero denotes a fixed-label expression, not a third null family.

\begin{lemma}[Directional identities]\label{lem:dir}
On a ray of sign \(\epsilon\), with fields evaluated on it,
\begin{equation}\label{eq:mt}
 (\log m_\epsilon)'=-2T,\qquad T'=2T(1+T-W_\epsilon),\qquad
 (\log(m_\epsilon T))'=2(1-W_\epsilon).
\end{equation}
Consequently
\begin{equation}\label{eq:null-directional-excess}
 \int_0^s(W_\epsilon-1)\,\dd r
 =\tfrac12\log\frac{(m_\epsilon T)(0)}{(m_\epsilon T)(s)}
 \longrightarrow+\infty.
\end{equation}
The characteristic pair obeys
\begin{equation}\label{eq:pair}
 (\partial_s-\epsilon D)Z_\epsilon
 =(2T-\tfrac12)Z_\epsilon+h_{-\epsilon}
 \begin{pmatrix}0&1\\-1&0\end{pmatrix}Z_\epsilon
 +\binom{-4T+(r_{-\epsilon}+2)/2}{3h_{-\epsilon}/2}.
\end{equation}
\end{lemma}
\begin{proof}
The logarithmic derivative of \(\mathcal J_\epsilon\) equals \(\epsilon C_\theta\) along the ray. The spatial term from \(\mu\) cancels it because \(C\mu=R\). Next \(W_\epsilon=W+\epsilon(uy+kz)/2\), so \eqref{eq:scal} gives \eqref{eq:mt}. The positive function \(m_\epsilon T=-m_\epsilon'/2\) is integrable, and its logarithmic derivative is at most two. On \([s-1,s]\) it is therefore at least \(e^{-2}(m_\epsilon T)(s)\), forcing the latter value to vanish at infinity. This proves \eqref{eq:null-directional-excess}. Finally add and subtract \eqref{eq:long}--\eqref{eq:trans}. The two reaction terms for \(r_\epsilon,h_\epsilon\) are \(2Tr_\epsilon-\epsilon y+k^2-z^2\) and \(2Th_\epsilon-k-r_\epsilon h_{-\epsilon}\), which give \eqref{eq:pair}. Thus on a ray of sign \(\epsilon\) it is \(Z_{-\epsilon}\) that is transported.
\end{proof}

\section{Jacobi area and the hyperbolic shape curve}\label{sec:area}
We compute Jacobi area directly to account for cancellations in the tidal equation. In this section \(h\) denotes speed in the hyperbolic plane. Here \(a\) will denote a starting time rather than an initial spatial label. Nolan \cite{nolan} uses Jacobi fields to analyze singularity strength in spherical symmetry. For related uses of Jacobi propagators in plane-wave optics see Harte \cite{harte}. Here the full two-dimensional orbit metric enters through the hyperbolic distance between two shapes. The notation \(D(r,t)\) for a length excess below is distinct from the differential operator \(D\).
\subsection{An exact Jacobi area formula}
The argument in this section also applies when the twist vanishes, using any constant determinant-one basis $X,Y$. Let $\gamma$ be a horizontal null geodesic, with affine parameter $\lambda$ increasing toward the zero-area endpoint, and use $s$ along $\gamma$. Fix any finite starting time $a$, put $\lambda_a=\lambda(a)$, and let $\zeta=\dd\lambda/\dd s$. Let $L_1=X,L_2=Y$ denote the commuting orbit Killing fields in the fixed adapted Killing basis. Their Gram matrix along the ray is
\[
 G(s)=(g(L_i,L_j))_{i,j=1}^2,\qquad \det G=R(s)^2,
 \qquad R(s)=R_*e^{-s}.
\]
The positive definite determinant-one matrix $\mathsf G=G/R$ represents the hyperbolic shape map $\Psi=(P,A)$ along the ray. In the basis used in Section \ref{sec:fields},
\[
 \mathsf G=\begin{pmatrix}e^{P}&e^{P}A\\ e^{P}A&e^{P}A^2+e^{-P}\end{pmatrix}.
\]
The hyperbolic metric is $\dd P^2+e^{2P}\dd A^2$. Its distance, denoted by $d_{\mathbb H}$, is normalized so that
\begin{equation}\label{eq:tipler-hyp-distance}
 \cosh d_{\mathbb H}(\Psi(r),\Psi(t))
 =\tfrac12\tr(\mathsf G(r)\mathsf G(t)^{-1}).
\end{equation}
This follows by invariance under congruence by determinant-one matrices and reduction of one endpoint to the identity and the other to $\operatorname{diag}(e^d,e^{-d})$; the invariant metric $\tfrac12\tr((\mathsf G^{-1}\dd\mathsf G)^2)$ equals the stated hyperbolic metric.

\begin{lemma}\label{lem:null-jacobi-reduction}
For every $s>a$, the screen Jacobi matrix with zero value at $\lambda_a$ and arbitrary independent initial screen derivatives has area equal to a positive constant times
\begin{equation}\label{eq:tipler-canonical-area}
 \mathcal A_a(s)=R(s)\det\left(\int_a^s\zeta(r)G(r)^{-1}\,\dd r\right).
\end{equation}
In particular, there are no screen conjugate points to $\lambda_a$ at finite later $s$. Moreover, with $F(r)=\zeta(r)/R(r)$ and $d(r,t)=d_{\mathbb H}(\Psi(r),\Psi(t))$,
\begin{equation}\label{eq:tipler-double-distance}
 \mathcal A_a(s)=R(s)\int_a^s\int_a^s F(r)F(t)\cosh d(r,t)\,\dd r\,\dd t.
\end{equation}
\end{lemma}
\begin{proof}
Use a parallel orthonormal frame on the null screen $V^\perp/\langle V\rangle$. Since $g(V,L_i)=0$, the restrictions of the Killing fields are screen Jacobi fields (the isometry flows send affinely parametrized geodesics to affinely parametrized geodesics). Denote their matrix in this frame by $Q$. It is invertible because $Q^{\mathsf t}Q=G>0$. A dot denotes affine differentiation in this proof. The Killing equation and $[L_i,L_j]=0$ imply
\[
 g(\nabla_V L_i,L_j)-g(L_i,\nabla_V L_j)
 =g(V,[L_i,L_j])=0.
\]
Hence $Q^{\mathsf t}\dot Q=\dot Q^{\mathsf t}Q$. The standard reduction of order for the symmetric screen Jacobi equation gives the matrix
\[
 J(\lambda)=Q(\lambda)\int_{\lambda_a}^{\lambda}(Q^{\mathsf t}Q)^{-1}(r)\,\dd r.
\]
For completeness, if $B$ denotes the integral, then $\dot B=G^{-1}$ and $\ddot B=-G^{-1}\dot G G^{-1}$. The Wronskian identity implies $2\dot Q=QG^{-1}\dot G$, so $2\dot Q\dot B+Q\ddot B=0$. Thus $QB$ solves the same Jacobi equation as $Q$, has zero initial value, and $\dot J(\lambda_a)=Q(\lambda_a)G(\lambda_a)^{-1}$ is invertible. Every other matrix with zero initial value is $J$ times a constant matrix, by uniqueness. For independent initial derivatives the multiplier is invertible. The integral $B$ is positive definite for $s>a$, and $|\det Q|=R$. This proves \eqref{eq:tipler-canonical-area} and the absence of screen conjugate points. This argument does not require orthogonal transitivity; the Killing fields span the screen along a horizontal null geodesic even when the spacetime twist is nonzero.

For symmetric $2$ by $2$ matrices the polarization of the determinant is $\tfrac12\tr(\operatorname{adj}H_1 H_2)$. Apply it to the integral of $F(r)\mathsf G(r)^{-1}$; since $\det\mathsf G=1$, \eqref{eq:tipler-hyp-distance} proves \eqref{eq:tipler-double-distance}.
\end{proof}

\subsection{Necessary and sufficient criterion on a full horizontal ray}
Write $\theta'(s)=\epsilon C$, $\epsilon\in\{-1,1\}$, and define the hyperbolic shape speed (not the mean curvature) by
\begin{equation}\label{eq:tipler-speed}
 h(s)=\left|\frac{\dd\Psi(s,\theta(s))}{\dd s}\right|_{\mathbb H}
      =\sqrt{(u+1+\epsilon y)^2+(k+\epsilon z)^2}.
\end{equation}
The Killing Jacobi basis gives the affine clock. In the notation of Lemma \ref{lem:null-jacobi-reduction}, $S_Q=\dot Q Q^{-1}$ is symmetric and satisfies the screen Riccati equation. Since $\tr S_Q=\dd\log R/\dd\lambda=-1/\zeta$, and the trace of the square of $\mathsf G^{-1}\dd\mathsf G/\dd s$ is $2h^2$, one has
\[
 \tr S_Q^2=\tfrac14\tr((G^{-1}\dot G)^2)
 =\frac{1+h^2}{2\zeta^2}.
\]
Taking the trace of the Riccati equation and using $\Ric(V,V)=0$ gives $\zeta'/\zeta=-(1+h^2)/2$, where the prime denotes $s$ differentiation. This confirms the clock using only the vacuum equation, the two Killing fields and the decreasing area along the ray. In particular,
\begin{equation}\label{eq:tipler-two-clocks}
 (\log F)'=\tfrac12(1-h^2),\qquad
 \left(\log\frac{\zeta^2}{R}\right)'=-h^2.
\end{equation}
For $a\le r\le t$, introduce the nonnegative length excess
\[
 D(r,t)=\int_r^t h(v)\,\dd v-d(r,t).
\]
For fixed $r$, it is nondecreasing in $t$ by the triangle inequality. For any finite initial $a$, let
\begin{align}
 U_0(t)&=\int_a^t h^2\,\dd r,\label{eq:tipler-U0}\\
 U_1(t)&=\tfrac12\int_a^t(h-1)^2\,\dd r+D(a,t).\label{eq:tipler-U1}
\end{align}
Both functions are nondecreasing. Whether either diverges is unchanged by moving $a$ to any other finite starting time: the integral terms change by finite constants, and the difference between length excesses with two fixed initial points is bounded by the length and distance of the intervening segment.

\begin{theorem}[Horizontal-null strong curvature criterion]\label{thm:horizontal-tipler-iff}
Assume a smooth vacuum areal development with two commuting Killing fields spanning spacelike two-planes and a horizontal null geodesic reaching $R=0$ ($s\to\infty$). Then its affine endpoint is finite, and it is Tipler strong, in the sense that every pair of screen Jacobi fields vanishing at any finite common parameter and having independent initial screen derivatives has area tending to zero, if and only if
\begin{equation}\label{eq:tipler-iff}
 U_0(\infty)=+\infty\quad\text{and}\quad U_1(\infty)=+\infty.
\end{equation}
If either condition fails, the screen area for every such pair has a strictly positive finite endpoint limit. In particular, failure of Tipler strength requires one of the following mutually exclusive regimes:
\begin{enumerate}[label=(\roman*),leftmargin=*]
 \item $\int_a^\infty h^2<\infty$;
 \item $\int_a^\infty(h-1)^2<\infty$ and the total length excess $D(a,t)$ stays bounded as $t\to\infty$.
\end{enumerate}
Consequently $\int h^2=\int(h-1)^2=\infty$ is a sufficient condition, without any assumption on the directions of the hyperbolic shape velocity. The theorem concerns the actual screen area, including all signed tidal cancellations.
\end{theorem}
\begin{proof}
Finite affine length follows from Lemma~\ref{lem:horizontal}. We estimate the exact canonical area in Lemma \ref{lem:null-jacobi-reduction}. Put
\[
 f(r)=e^{-U_0(r)},\qquad b_1(r)=\tfrac12(h(r)-1)^2,
 \qquad c_a=\frac{\zeta(a)^2}{R(a)}>0,
\]
\begin{equation}\label{eq:tipler-kernel}
 B_*(t)=\int_a^t f(r)\exp\left[-\int_r^t b_1(v)\,\dd v-D(r,t)\right]\dd r.
\end{equation}
For $r\le t$, substitution of \eqref{eq:tipler-two-clocks} and the definition of $D$ gives the exact identity
\begin{align*}
 R(s)F(r)F(t)e^{d(r,t)}
 &=R(s)F(r)^2\exp\left(\int_r^t\tfrac12(1-h^2)\,\dd v+d(r,t)\right)\\
 &=c_a e^{-(s-t)}f(r)
       \exp\left[-\int_r^t b_1-D(r,t)\right].
\end{align*}
All time integrals on the right are with respect to $s$-time. Since $\tfrac12 e^d\le\cosh d\le e^d$ for $d\ge0$, symmetry of the double integral yields the two-sided comparison
\begin{equation}\label{eq:tipler-kernel-comparison}
 c_a\int_a^s e^{-(s-t)}B_*(t)\,\dd t
 \le\mathcal A_a(s)\le
 2c_a\int_a^s e^{-(s-t)}B_*(t)\,\dd t.
\end{equation}

A uniform tail estimate for the inner kernel is crucial. For any $a\le b\le t$, split $[b,t]$ into $h\ge1/2$ and $h<1/2$. On the first set $h^2\ge1/4$ and $f'=-h^2 f$, so its contribution to the integral in \eqref{eq:tipler-kernel} is at most $4f(b)$. On the other set $b_1\ge1/8$, $f(r)\le f(b)$, and
\[
 \int_b^t b_1(r)\exp\left(-\int_r^t b_1\right)\dd r
 =1-\exp\left(-\int_b^t b_1\right)\le1.
\]
Its contribution is at most $8f(b)$. In particular
\begin{equation}\label{eq:tipler-kernel-tail}
 \int_b^t f(r)e^{-\int_r^t b_1-D(r,t)}\,\dd r\le12 f(b),
 \qquad B_*(t)\le12.
\end{equation}
This estimate does not assume a bounded shape speed, a bound on its derivatives, or integrability of $f$ itself.

Suppose first that \eqref{eq:tipler-iff} holds. Then $f(b)\to0$. For every fixed $r$, either $\int_r^t b_1\to\infty$ or $D(r,t)\to\infty$, because the corresponding sum based at $a$ tends to infinity and changing the basepoint costs a bounded amount. Thus on every fixed $[a,b]$ the integrand in \eqref{eq:tipler-kernel} tends to zero pointwise and is bounded by one. Dominated convergence and \eqref{eq:tipler-kernel-tail}, followed by $b\to\infty$, prove $B_*(t)\to0$. Its boundedness and the exponential convolution in \eqref{eq:tipler-kernel-comparison} imply $\mathcal A_a(s)\to0$.

Conversely, if $U_0(\infty)<\infty$, then $\zeta(s)^2/R(s)$ has a positive limit by \eqref{eq:tipler-two-clocks}. For $r\in[s-1,s]$, $(\log F)'\le1/2$ gives $F(r)\ge e^{-1/2}F(s)$. Restricting \eqref{eq:tipler-double-distance} to this last square and using $\cosh d\ge1$ yields
\[
 \mathcal A_a(s)\ge e^{-1}R(s)F(s)^2
 =e^{-1}\frac{\zeta(s)^2}{R(s)},
\]
which has positive lower limit. If instead $U_1(\infty)<\infty$, then $\int_r^t b_1+D(r,t)\le U_1(\infty)$, since the triangle inequality gives $D(a,t)\ge D(a,r)+D(r,t)$. Restriction to $r\in[a,a+1]$ in \eqref{eq:tipler-kernel} gives a strictly positive lower bound on $B_*(t)$ for $t\ge a+1$. The lower bound in \eqref{eq:tipler-kernel-comparison} again gives a positive lower limit for the area. The two failure regimes cannot both hold because $h^2+\tfrac12(h-1)^2\ge1/3$.

Finally, the positive finite endpoint limit in either failure regime follows from vanishing of the Jacobi Wronskian, independently of the spacetime twist. Indeed $J$ in Lemma \ref{lem:null-jacobi-reduction} has zero Wronskian (it vanishes at the initial parameter), so $\dot J J^{-1}$ is symmetric. Its trace and trace-free part obey the vacuum null Raychaudhuri identity. With $r_J=\sqrt{\mathcal A_a}$ and $\sigma_J$ the trace-free part, this gives $\ddot r_J=-\tfrac12\|\sigma_J\|^2r_J\le0$. There is no intervening conjugate point, and a positive concave function on a finite remaining affine interval has a finite nonnegative endpoint limit. The lower bounds above make it positive. All statements hold for every finite $a$ by basepoint independence and for every independent initial pair by Lemma \ref{lem:null-jacobi-reduction}.
\end{proof}

\section{The critical state on a single ray}\label{sec:single}
Fix a horizontal null ray of sign \(\epsilon\). The definitions give
\[
 \tfrac12(h^2-1)=(W_\epsilon-1)+\tfrac14E_\epsilon .
\]
Together with \eqref{eq:null-directional-excess} and \eqref{eq:tipler-two-clocks} this implies
\begin{equation}\label{eq:null-affine-area-blowup}
 \int_0^\infty h^2\,\dd s=\infty,\qquad
 \log\frac{(\zeta/R)(0)}{(\zeta/R)(s)}
 =\int_0^s\big(W_\epsilon-1+E_\epsilon/4\big)\,\dd r\longrightarrow+\infty .
\end{equation}
This already gives the tidal assertion in Theorem~\ref{thm:individual}. Indeed, choose the orientation of the parallel screen frame so that \(\det Q=R\). The Killing Jacobi matrix solves \(\ddot Q+\mathcal T Q=0\), where the dot is the affine derivative and \(\mathcal T\) is the screen tidal operator. Were \(\int\|\mathcal T\|\,\dd\lambda\) finite on the remaining finite affine interval, Gronwall applied to the first-order system for \((Q,\dot Q)\) would bound both matrices. But \(|(\det Q)^{\displaystyle\cdot}|=R/\zeta\to\infty\).

\begin{proposition}[Critical square-integrability test]\label{prop:critical}
For each horizontal null ray the following are equivalent:
\begin{enumerate}[label=(\roman*),leftmargin=*]
\item The endpoint is weak in the screen sense of Section~1.
\item \(\int_0^\infty E_\epsilon(s,\Theta_\epsilon(s,a))\,\dd s<\infty\).
\item \(\int_0^\infty(E_0+T^2)(s,\Theta_\epsilon(s,a))\,\dd s<\infty\).
\end{enumerate}
In this case \(T\to0\), \(Z_{-\epsilon}\to0\), \(P+s\to-\infty\) and \(G_{22}\to\infty\) along the ray. These statements do not assert pointwise convergence of every component.
\end{proposition}
\begin{proof}
By \eqref{eq:null-affine-area-blowup}, $U_0(\infty)=\int_0^\infty h^2=\infty$. Here \(a\) again denotes a spatial label, and the starting time in \(U_0,U_1\) is zero. Theorem \ref{thm:horizontal-tipler-iff} says that (i) is equivalent to $U_1(\infty)<\infty$, where
\[
 U_1(s)=\tfrac12\int_0^s(h-1)^2\,\dd r+D(0,s),\qquad
 D(0,s)=\int_0^s h\,\dd r-d_{\mathbb H}(\Psi(0),\Psi(s)).
\]
We first eliminate the distance term from this criterion. Since $|P'|\le h$, we have
\begin{equation}\label{eq:null-critical-length}
 E_\epsilon=(h-1)^2+2(h+P'),\qquad h+P'\ge0.
\end{equation}
Also $d_{\mathbb H}(\Psi(0),\Psi(s))\ge -[P(s)-P(0)]$, since $P$ is a unit-gradient target coordinate. It follows that $U_1(s)\le\tfrac12\int_0^s E_\epsilon$. Thus (ii) implies (i).

Conversely suppose $U_1$ is bounded. Cauchy--Schwarz applied to the square-integrable function $h-1$ gives $\int_0^s h=s+o(s)$ and $\int_0^s h^2=s+o(s)$. Expanding the definition of $W_\epsilon$ gives
\[
 4\int_0^s(W_\epsilon-1)=\int_0^s h^2-3s-2[P(s)-P(0)].
\]
By \eqref{eq:null-directional-excess} the left side tends to $+\infty$. Together with $-\Delta P\le\int_0^s h$, this gives $P(s)/s\to-1$. In particular the upper-half-plane height $b(s)=e^{-P(s)}$ tends to $+\infty$.

Fix $t\ge0$. For $s\to\infty$, the elementary upper-half-plane distance formula gives
\begin{equation}\label{eq:null-busemann-limit}
 d_{\mathbb H}(\Psi(t),\Psi(s))-d_{\mathbb H}(\Psi(0),\Psi(s))
 \longrightarrow P(t)-P(0).
\end{equation}
Indeed $\cosh d(\Psi(t),\Psi(s))=[(A(s)-A(t))^2+b(s)^2+b(t)^2]/[2b(s)b(t)]$. For two fixed starting points the ratio of these numerators tends to one, regardless of the growth of $A(s)$, because $b(s)\to\infty$ and the difference of the numerators is $O(1+|A(s)|)$. Both distances tend to infinity. Taking their difference using $\operatorname{arcosh} x=\log(2x)+o(1)$ yields \eqref{eq:null-busemann-limit}. The triangle/length inequality on the segment from $t$ to $s$ now yields
\[
 \int_0^t h +d(\Psi(t),\Psi(s))-d(\Psi(0),\Psi(s))\le D(0,s).
\]
Passing to the limit gives $\int_0^t(h+P')\le\sup_s D(0,s)$ for every $t$. With \eqref{eq:null-critical-length} this proves (ii). In fact the same argument, combined with the upper bound for $D$, shows $D(0,\infty)=\int_0^\infty(h+P')$ in this finite regime.

It remains to control the full state, rather than only one directional combination. Put $f=r_\epsilon+2$ and $g=h_\epsilon$. Under (ii), $f,g\in L^2(\dd s)$ and $E_\epsilon=f^2+g^2\in L^1$. We have the exact expression
\begin{equation}\label{eq:null-weak-twist-defect}
 W_\epsilon-1=-f+\tfrac14 E_\epsilon.
\end{equation}
For each fixed $L>0$, the integral of its absolute value on $[s,s+L]$ tends to zero. By positivity in the directional Riccati equation in \eqref{eq:mt},
\[
 T(s)\le \left(2\int_0^L\exp\left[-2\int_s^{s+v}(W_\epsilon-1)\,\dd r\right]\dd v\right)^{-1}.
\]
For each fixed $L$ this bounds $\limsup T(s)$ by $1/(2L)$. Letting $L\to\infty$ proves $T\to0$, in particular $T$ is bounded on the full ray. The Riccati equation and \eqref{eq:null-weak-twist-defect} give
\[
 T'=2T^2+2Tf-\tfrac12 T E_\epsilon\ge T^2-f^2-\tfrac12 T E_\epsilon.
\]
Integrate this inequality over $[0,s]$. Boundedness of $T$, together with integrability of $f^2$ and $E_\epsilon$, proves $\int_0^\infty T^2<\infty$.

The other directional pair satisfies a damped system along this \emph{same} ray, since its transporting operator has sign $\epsilon$. More explicitly, for $Z=(r_{-\epsilon}+2,h_{-\epsilon})^{\mathsf t}$, Equation~\eqref{eq:pair} gives
\begin{equation}\label{eq:null-weak-opposite-system}
 Z'=\left(2T-\tfrac12\right)Z+
 g\begin{pmatrix}0&1\\-1&0\end{pmatrix}Z+
 \begin{pmatrix}-4T+f/2\\3g/2\end{pmatrix}.
\end{equation}
The last vector is square-integrable. The skew matrix contributes zero to $(|Z|^2)'$; on a sufficiently late tail $T\le1/8$, and Young's inequality gives $(|Z|^2)'\le-c|Z|^2+C_0(T^2+f^2+g^2)$ for absolute $c,C_0>0$. Integrating proves $Z\in L^2$, and the exponentially damped convolution bound proves $Z\to0$ (split the convolution at a fixed late time and use the $L^1$ tail of the forcing squared). The linear relations between $r_\pm,h_\pm$ and $u,y,k,z$ prove (iii). The reverse implication (iii)$\Rightarrow$(ii) follows from the definition of $E_\epsilon$. 

For any scalar $F\in L^2(0,\infty)$, splitting at a fixed time $b$ and applying Cauchy--Schwarz to the tail gives $\int_0^s |F|=o(\sqrt{s})$. Apply this to $T$ and $f$. Since $(P+s)'=f$, it gives $\int_0^s T=o(\sqrt s)$ and $P+s=o(\sqrt s)$. On the other hand \eqref{eq:null-directional-excess} and \eqref{eq:null-weak-twist-defect} imply $-\int_0^s f\to+\infty$. Hence $P+s\to-\infty$. The original Gram matrix has $G_{22}=R(e^{P}A^2+e^{-P})$, so $G_{22}\ge R_*e^{-(P+s)}\to\infty$. The strictly positive finite Jacobi area limit is part of Theorem \ref{thm:horizontal-tipler-iff}.
\end{proof}

This proves the rest of Theorem~\ref{thm:individual}, including the area limit by Theorem~\ref{thm:horizontal-tipler-iff}. In particular, boundedness of both Killing norms along a tail suffices for strength.

\paragraph{Checks on the twist hypothesis.}
Take the flat Kasner metric of Section~5 with generators \(\partial_x,\partial_y\) and a horizontal null ray of unit \(z\)-momentum. Its affine time to the endpoint is \(t\). In the parallel screen the Jacobi map with zero initial value and identity initial derivative is \((\lambda-\lambda_a)\mathrm{Id}\). Its limiting determinant is positive. With \(X=\partial_x\) one has \(P'=-1\); interchanging the generators with a sign gives \(P'=1\). In both bases \(A=0\). Thus the directional test \eqref{eq:introcriterion} would depend on an arbitrary choice if one dropped the nonzero-twist hypothesis. For nonzero twist the admissible changes \(X\mapsto cX,\ Y\mapsto c^{-1}Y+dX\) send \(P\) to \(P+2\log|c|\) and \(A\) to \(c^{-2}A+d/c\), leaving \eqref{eq:introcriterion} invariant.

\paragraph{A nonzero-twist test.}
In the Kasner family of Section~5, \(A=0\) and \(P=2w\log t-\log R\). Since \(\dd\log R/\dd\log t\to 1-q\),
\[
 P'+1\longrightarrow 2-\frac{2w}{1-q}=\frac{2p}{1-q}\ne0
\]
for the nonflat exponents under consideration. Thus both horizontal families are strong at every label in these examples, including the example violating the quadratic affine bound.

\section{Comparing rays and fixed spatial labels}\label{sec:transport}
We now ask how often the finite integral in the single-ray criterion can occur. Define the two accumulated defects
\begin{equation}\label{eq:critical-potential-actions}
 Q_0(s,x)=\int_0^s E_0(t,x)\dd t,\qquad
 Q_\epsilon(s,a)=\int_0^s E_\epsilon(t,\Theta_\epsilon(t,a))\dd t.
\end{equation}
\begin{theorem}[Exact critical action transport]\label{thm:critical-potential-transport}
Define the fixed-label and null potentials by
\begin{align}
 \mathcal L_0(s,x)&=P(s,x)+s-\tfrac12\log(\mu T)(s,x),\label{eq:critical-potential-normal}\\
 \mathcal L_\epsilon(s,a)&=P(s,\Theta_\epsilon(s,a))+s
 -\tfrac12\log[m_\epsilon(s,a)T(s,\Theta_\epsilon(s,a))].\label{eq:critical-potential-null}
\end{align}
They obey the exact identities
\begin{equation}\label{eq:critical-potential-monotonicity}
 \partial_s\mathcal L_0=\tfrac14E_0,\qquad
 \partial_s\mathcal L_\epsilon=\tfrac14 E_\epsilon(s,\Theta_\epsilon),\qquad
 \log\mathcal J_\epsilon=2(\mathcal L_0(s,\Theta_\epsilon)-\mathcal L_\epsilon(s,a)).
\end{equation}
With \(w(x)=\exp[-2\mathcal L_0(0,x)]>0\), one has the identity
\begin{equation}\label{eq:weighted-transport}
 \boxed{\displaystyle
 \int_{S^1}w(a)e^{-Q_\epsilon(s,a)/2}\,\dd a
 =\int_{S^1}w(x)e^{-Q_0(s,x)/2}\,\dd x .}
\end{equation}
It holds for both signs and \(0\le s\le\infty\), with \(e^{-\infty}=0\).
In particular the finite-action sets $\{Q_0(\infty,\cdot)<\infty\}$ and $\{Q_\epsilon(\infty,\cdot)<\infty\}$ are Lebesgue-null simultaneously, for both signs. Their positive-measure properties are equivalent. No uniform bound on the fields at late times is needed.
\end{theorem}
\begin{proof}
At a fixed label $\partial_s\log(\mu T)=2(1-W)$ by the two scalar areal equations. Thus
\[
 (\mathcal L_0)_s=u+2-(1-W)=u+1+W=E_0/4.
\]
Along the null flow, equation~\eqref{eq:mt} gives $(\log(m_\epsilon T))'=2(1-W_\epsilon)$, where $4W_\epsilon=(u+\epsilon y)^2+(k+\epsilon z)^2$. Since $(P\circ\Theta_\epsilon)'=1+u+\epsilon y$, the identical completion of the square gives the second derivative formula in \eqref{eq:critical-potential-monotonicity}. The third follows by subtraction, with no approximation to the flow Jacobian. In particular, writing $x=\Theta_\epsilon(s,a)$,
\begin{equation}\label{eq:critical-exact-jacobian}
 \log\mathcal J_\epsilon(s,a)=2[\mathcal L_0(0,x)-\mathcal L_0(0,a)]
     +\tfrac12[Q_0(s,x)-Q_\epsilon(s,a)].
\end{equation}
All logarithms concern strictly positive smooth fields at finite times, with their fixed initial normalizations.

Exponentiating \eqref{eq:critical-exact-jacobian} and rearranging gives the pointwise pullback identity at finite \(s\):
\[
 w(x)e^{-Q_0(s,x)/2}\mathcal J_\epsilon(s,a)
   =w(a)e^{-Q_\epsilon(s,a)/2},\qquad x=\Theta_\epsilon(s,a).
\]
Change variables on the circle to get \eqref{eq:weighted-transport}. Both accumulated defects increase to their extended limits. The integrands are bounded by the fixed smooth weight \(w\). Dominated convergence gives the identity at infinity on the two fixed integration domains. Each limiting integral is zero exactly when its finite-action set is null. This argument passes no limit through the Jacobian or the moving spatial argument.
\end{proof}

\section{From time integrals to uniform convergence}\label{sec:recovery}
Write \(\mathcal V=(u,y,k,z,T)\), \(K(-2)=(-2,0,0,0,0)\) and
\[
 F_*=\{x: Q_0(\infty,x)<\infty\}.
\]
All spatial intervals below are taken in local lifts of the circle. The letter \(A\) in a width denotes a positive number, unrelated to the metric coefficient. The next step must exclude short large excursions near a typical fixed label. Square integrability in time alone does not exclude them.
\begin{theorem}[Critical square-integrability rigidity at typical fixed labels]\label{thm:critical-L2-tube}
For almost every $x\in F_*$, in the original Lebesgue measure, for each fixed $0<A<\infty$ one has $\rho(s,x)\to\infty$ and
\begin{equation}\label{eq:critical-L2-uniform-tube}
 \sup_{|\theta-x|\le A/\rho(s,x)}\left(
  |\mathcal V(s,\theta)-K(-2)|+
  \left|\log\frac{\rho(s,\theta)}{\rho(s,x)}\right|\right)\longrightarrow0.
\end{equation}
\end{theorem}
\begin{proof}
The proof first controls the scale \(1/\rho\), then uses two balance laws to propagate small integrated defects from nearby fixed labels. Finally a positive flux estimate on null segments and damping give uniform pointwise control. We use \(C_i\) for positive constants, reserving \(C=1/\rho\) for the characteristic speed.

\emph{Step 1: small twist and uniformly good sets.}
At each $x\in F_*$ the twist equation has the following bound on each forward interval in logarithmic time of length $l>0$,
\begin{equation}\label{eq:critical-normal-riccati-bound}
 T(s,x)\le\left(2\int_0^l\exp\left[-2\int_s^{s+r}(W(t,x)-1)\dd t\right]\dd r\right)^{-1} .
\end{equation}
This follows by the integrating factor for $1/T$ in \eqref{eq:scal}. Since $W-1=-(u+2)+E_0/4$, the integral of the absolute value of $W-1$ on any fixed length window tends to zero by Cauchy--Schwarz and the squared tail of $E_0$. Taking $s\to\infty$ in this estimate and then $l\to\infty$ proves $T(s,x)\to0$. These statements are uniform on any measurable set $F\subset F_*$ on which $\sup_F\int_S^\infty E_0\to0$. For completeness, $T_s=2T^2+2T(u+2)-T E_0/2\ge T^2-(u+2)^2-T E_0/2$ also shows that $\int T^2<\infty$ at these labels, since $T$ is bounded there. We will use the uniform small twist, not a common pointwise shape bound. By Egorov's theorem and countable exhaustion, such sets $F$ cover $F_*$ up to a null set. For example, apply Egorov to the decreasing tail functions at integer times and select sets with complement of measure at most $1/n$; their union covers almost everywhere.

On each such $F$, $\rho_s/\rho=1-2T\to1$ uniformly. With $B_x(s)=1+\int_0^s\rho(t,x)\dd t$, this yields $\rho(s,x)\to\infty$ and $B_x(s)/\rho(s,x)\to1$ uniformly on $F$. Indeed, after a common late time the logarithmic rate lies in $[1-\delta,1]$ for arbitrarily small $\delta>0$; integrate the two exponential comparisons, and the uniformly bounded initial segment becomes negligible.

\emph{Step 2: optical comparison from density, without a state bound.}
We first establish the deterministic bounds
\begin{equation}\label{eq:critical-global-optical-distortion}
 |\partial_\theta\log\rho(t,\theta)|\le C_0 B_{\theta}(t),\qquad
 |\partial_\theta(B_{\theta}(t)^{-1})|\le C_0.
\end{equation}
Here the subscript on \(B\) denotes its base point. We use the relations $\partial_s(\rho T)=(3-2W)\rho T$, $2\int_0^s\rho T=\rho(0)+B(s)-1-\rho(s)$, and $|\partial_\theta T|\le2\rho TW$. In particular \(2\int_0^s\rho TW=3\int_0^s\rho T+(\rho T)(0)-(\rho T)(s)\le C_0 B_\theta(s)\). Differentiating \((\log\rho)_s=1-2T\) and integrating gives the first bound. Integration of $|\partial_\theta\rho|\le C_0\rho B$ gives the second. The constants depend on the smooth initial slice but not on late-state bounds.

Select a measurable $F_1\subset F$ with uniform density of $F$ at its centers, namely
\[
 \sup_{z\in F_1,\ 0<h\le h_0}|[z-h,z+h]\setminus F|/(2h)\to0\quad(h_0\downarrow0).
\]
Countably many such choices cover almost all of $F$ by the density theorem and Egorov (the suprema can be taken over rational radii). We first work near centers $z\in F_1$. Choose a fixed small $b>0$ such that for $|\theta-z|\le 2b/\rho(s,z)$ and $0\le t\le s+1$, the reciprocal bound in \eqref{eq:critical-global-optical-distortion} gives $B_{\theta}(t)\le2B_z(t)$. It suffices to take $4bC_0C_1<1$. This choice is possible uniformly on the selected sets for all late $s$, because $B_z(s+1)\le C_1\rho(s,z)$. Hence on this region
\begin{equation}\label{eq:critical-optical-local-bound}
 |\partial_\theta\log\rho(t,\theta)|\le C_2 B_z(t).
\end{equation}
Uniform density means that every point in the smaller interval of radius $b/\rho(s,z)$ lies within $o(1/\rho(s,z))$ of a point $w\in F$ in the larger interval, with a uniform error. Otherwise the intervening gap would occupy a fixed fraction of a larger centered interval. Thus \eqref{eq:critical-optical-local-bound} makes the logarithmic ratio of $\rho(t,\theta)$ to $\rho(t,w)$ equal to $o(1)$ uniformly for $t\le s+1$. For $s-l\le t\le s$ with $l$ fixed, put $I_\theta(t)=\int_{t-1}^t T(v,\theta)\,dv$ and $h(t)=\log(\rho(t,\theta)/\rho(t,w))$. Then
\[
 2(I_\theta(t)-I_w(t))=h(t-1)-h(t)=o(1).
\]
Since $I_w(t)=o(1)$ uniformly, integration of $(\log(1+T))_t\le2T$ from a point where $T\le I_\theta(t)$ gives $T(t,\theta)\le(1+I_\theta(t))e^{2I_\theta(t)}-1=o(1)$. We have obtained uniform small twist near all the centers on each of these fixed windows, without having controlled the shape components there.

At time $s-l$ the log ratio between $\rho(s-l,\theta)$ and $\rho(s-l,z)$ is bounded by $C_2 b B_z(s-l)/\rho(s,z)\le C_3 b e^{-l/2}$ for late $s$ and fixed $l$. Integrate the logarithmic rate to $s$. The difference of twist integrals is $o(1)$ for each fixed $l$. Let $s\to\infty$, then $l\to\infty$. This proves the stronger comparison
\begin{equation}\label{eq:critical-optical-small-width}
 \sup_{|\theta-z|\le b/\rho(s,z)}\left(
 T(s,\theta)+\left|\log\frac{\rho(s,\theta)}{\rho(s,z)}\right|\right)\to0
\end{equation}
uniformly over $z\in F_1$.

Take now $x\in F_1$ which is a density point of $F_1$. For arbitrary fixed $A$, place a finite grid of spacing at most $b/(4\rho(s,x))$ across the desired interval of radius $A/\rho(s,x)$, including the center, and move each other grid point to a point of $F_1$ within $o(1/\rho(s,x))$. Such points exist by density at $x$. Starting from $x$ and proceeding in both directions, apply \eqref{eq:critical-optical-small-width} by finite induction: successive centers are within $b/\rho(s,z)$ of the preceding center, since their scales have ratio $1+o(1)$. The resulting intervals cover the desired interval and their relative scale errors tend to zero. Thus the same comparison holds at $x$ on every fixed width $A/\rho(s,x)$. In particular, in the rescaled coordinates
\begin{equation}\label{eq:critical-rescaling}
 t=r-s,\qquad \eta=\rho(s,x)(\theta-x),\qquad m(t,\eta)=\rho(r,\theta)/\rho(s,x),
\end{equation}
on every fixed compact rectangle in $(t,\eta)$,
\begin{equation}\label{eq:critical-rescaled-coefficients}
 m(t,\eta)\to e^t,\qquad T(t,\eta)\to0
\end{equation}
uniformly as $s\to\infty$. To verify the time-window assertion, use the comparison on a larger fixed spatial width at each $r=s+t$, since $\rho(s+t,x)/\rho(s,x)\to e^t$ uniformly for bounded $t$. This proves \eqref{eq:critical-rescaled-coefficients}, not just a statement on a single slice.

\emph{Step 3: propagation of integrated relative energy from timelike lines.}
Set \(P_\pm=|Z_\pm|^2\), so that \(P_++P_-=2E_0\). In logarithmic time variable \(r=s+t\) the equation for \(Z_\pm\) is \eqref{eq:pair} with \(s\) replaced by \(r\).
The potentially large skew coefficient drops out of the squared norm equation. In the rescaled coordinates $m_t=(1-2T)m$; consequently
\begin{equation}\label{eq:critical-relative-energy-pair}
 \partial_t(mP_\pm)\mp\partial_\eta P_\pm=mG_\pm,\qquad
 |G_\pm|\le C_4(P_++P_-+T^2)
\end{equation}
whenever $T\le1$. This bound does not require a bound on $Z_\pm$. In fact, with \(F_\pm=(-4T+(r_{\mp}+2)/2,3h_{\mp}/2)^{\mathsf T}\), we have \(G_\pm=2TP_\pm+2 Z_\pm^{\mathsf T}F_\pm\).

We show on each fixed rectangle, with slightly larger rectangles available, that the relative energy is small both on timelike lines in integrated time and on whole spatial slices. Fix a time interval $[-H,H]$ and spatial interval $[-A,A]$. On a larger rectangle $[-H-2,H+2]\times[-A-1,A+1]$ the functions $m$ have common positive lower and finite upper bounds by \eqref{eq:critical-rescaled-coefficients}; call an upper bound $m_1$. The rescaled set of vertical labels from $F$ is asymptotically dense in the spatial interval since $x$ is a density point of $F_1\subset F$. At such a vertical line the time integral of $P_++P_-$ on the enlarged interval tends uniformly to zero by the defining uniform squared tail of $F$.

Choose such a line $\eta_0$ within $o(1)$ of the target $\eta$. Write $\Phi=P_++P_-$ and $B=m(P_+-P_-)$. Then $\partial_\eta\Phi=\partial_t B+m(G_--G_+)$. Along $\eta_d=\eta_0+\sigma d$ toward $\eta$, with $\sigma=\pm1$ and $0\le d\le|\eta-\eta_0|$, put $t_\pm=\pm(H+1-v_0d)$ for fixed $v_0>m_1$. For $I(d)=\int_{t_-}^{t_+}\Phi(t,\eta_d)\,dt$ we obtain
\[
 I'=(\sigma B-v_0\Phi)(t_+,\eta_d)+(-\sigma B-v_0\Phi)(t_-,\eta_d)
 +\sigma\int_{t_-}^{t_+}m(G_--G_+)\,dt .
\]
Both endpoint terms are nonpositive since $|B|\le m_1\Phi$. Hence $I'\le C_5(I+\sup T^2)$ with the supremum on the enlarged rectangle. The window contains $[-H,H]$ for late $s$. Gronwall and $I(0)=o(1)$ give
\begin{equation}\label{eq:critical-vertical-small}
 \sup_{|\eta|\le A}\int_{-H}^{H}(P_++P_-)(t,\eta)\dd t\longrightarrow0.
\end{equation}
The shrinking windows contain $[-H,H]$ for the chosen distances $o(1)$. All choices and estimates are uniform on the fixed rectangle. No interpolation from pointwise values on the dense good set is used.

For the spatial slice estimate, first use \eqref{eq:critical-vertical-small} on a slightly enlarged time interval and choose a slice just before $-H$ with integrated relative energy $o(1)$ on $[-A,A]$. Add the two balance laws \eqref{eq:critical-relative-energy-pair} and integrate from that slice to each $t\in[-H,H]$. The absolute integral of the boundary flux is $o(1)$ by the same vertical estimates at $\eta=\pm A$, and the integrated source is $o(1)$ by \eqref{eq:critical-vertical-small} and uniform smallness of $T$. The positive lower bound of $m$ then gives
\begin{equation}\label{eq:critical-slice-small}
 \sup_{|t|\le H}\int_{-A}^{A}(P_++P_-)(t,\eta)\dd\eta\longrightarrow0.
\end{equation}
These two estimates apply on arbitrary fixed finite rectangles about the chosen center.

\emph{Step 4: from relative energy to pointwise convergence on the full shrinking tube.}
We recover the missing null traces using positive outgoing flux, rather than a Sobolev trace of an $L^2$ field. Start two opposite outward nulls at any point $(r,\theta)$ with $|\theta-x|\le A/\rho(r,x)$ and follow them for one unit of logarithmic time. In the rescaling about time $r$, both stay in a larger fixed rectangle, by \eqref{eq:critical-rescaled-coefficients} and the speeds $\pm1/m$. Integrate the sum of \eqref{eq:critical-relative-energy-pair} over the growing interval between the two curves. Its initial energy is zero. In rescaled coordinates let \(\eta_\pm'=\pm1/m(t,\eta_\pm)\) and \(\eta_+(0)=\eta_-(0)\). The identity is
\begin{align*}
 \frac{\dd}{\dd t}\int_{\eta_-}^{\eta_+}m(P_++P_-)\,\dd\eta
  ={}&2P_+(t,\eta_+)+2P_-(t,\eta_-)\\
    &+\int_{\eta_-}^{\eta_+}m(G_++G_-)\,\dd\eta .
\end{align*}
At the right boundary the energy derivative has contribution $2P_+$ and at the left $2P_-$, since the sum has flux $-(P_+-P_-)$ and the speeds are $\pm1/m$. Both are nonnegative. The final energy is $o(1)$ by \eqref{eq:critical-slice-small}, and the absolute integrated bulk source is $o(1)$ by \eqref{eq:critical-vertical-small}. It follows uniformly over these starting points that
\begin{equation}\label{eq:critical-relative-null-flux}
 \int_r^{r+1}|Z_\epsilon(t,\theta_\epsilon(t))|^2\dd t\longrightarrow0,
 \qquad \theta_\epsilon'=\epsilon C,
\end{equation}
where $Z_\epsilon$ is the opposite pair to the one transported along this ray. The larger rectangle can be chosen in advance: on \(0\le t\le1\), uniform convergence of \(m\) to \(e^t\) on width \(A+3\) bounds both speeds by two for late starting times.

Fix $A>1$. The region $|\theta-x|\le A/\rho(r,x)$ has both null characteristics outgoing relative to its moving lateral boundaries on a sufficiently late tail: the radius has derivative $-(1-2T(r,x))A/\rho(r,x)$, while $C(r,\theta)=(1+o(1))/\rho(r,x)$ at the boundaries. Because $A>1$ and the comparison of Step 2 holds at every late time, any characteristic followed backwards from inside stays inside the tube down to a fixed late slice. Along a ray of sign $\epsilon$ equation \eqref{eq:pair} transports $Z_{-\epsilon}$; on the tube $T$ is uniformly small. Its norm therefore satisfies the damping inequality
\[
 \frac{\dd}{\dd r}|Z_{-\epsilon}|\le -\tfrac14|Z_{-\epsilon}|+4T+C_5|Z_\epsilon|,
\]
in the upper derivative sense, for late $r$. The skew term is again irrelevant. By \eqref{eq:critical-relative-null-flux} and Cauchy--Schwarz, the forcing on each unit segment beginning sufficiently late inside the tube has $L^1$ norm tending to zero uniformly. Let $F(r)$ be the supremum of $\max_\pm |Z_\pm|$ on the tube slice at $r$. Following the two characteristics back one unit and integrating forward yields $F(r)\le e^{-1/4}F(r-1)+o(1)$ uniformly for real $r\to\infty$. Given any $\delta>0$, start where the error is bounded by $\delta$. Iteration down to the first compact unit interval, on which $F$ is bounded, gives $\limsup F\le\delta/(1-e^{-1/4})$. Together with Step 2 this proves \eqref{eq:critical-L2-uniform-tube}. Smaller widths follow by restriction.
\end{proof}

\section{Excluding the critical limit at almost every center}\label{sec:rigidity}
We need only the velocity \(-2\). At this velocity one first spatial derivative is neutral. Keeping that derivative explicitly lets us use a second-order estimate.

\begin{proposition}[Countability of critical centers]\label{prop:count}
There are at most countably many \(x\) with \(\rho(s,x)\to\infty\) for which \eqref{eq:critical-L2-uniform-tube} holds at width \(A=3\).
\end{proposition}
\begin{proof}
Fix such a center and denote the closed interval of this width by \(I_s\). Use the spatial coordinate
\[
 \xi(s,\theta)=\int_x^\theta \rho(s,\vartheta)\,\dd\vartheta .
\]
Then \(D=\partial_\xi\) at fixed time and the endpoints in this coordinate tend to \(-3,3\). In the original \(\theta\) coordinate the half-width has derivative \(-3(1-2T(s,x))/\rho(s,x)\). The speeds \(0,\pm C\) are all strictly outgoing relative to the moving endpoints at late times, by the assumed scale comparison. In particular their backwards curves from the interval remain inside it.

We use upper right derivatives of sup norms on \(I_s\). For a smooth scalar \(f\) with transport speed \(c\) from this list, the derivative of \(\sup_{I_s}|f|\) is bounded above by the largest signed source \(\operatorname{sgn}(f)(\partial_s+c\partial_\theta)f\) at an absolute maximum when the norm is positive. Indeed, pull back to a fixed interval, take a convergent subsequence of maximizing points at times decreasing to the given time, and use the one-sided spatial derivative at an endpoint. The relative velocity there gives a nonpositive contribution. At zero use the absolute source. The same argument applies to finite maxima, and these norms are locally Lipschitz in time.

\paragraph{Step 1. Two derivatives.}
Write \(\partial_s\mathcal V=B D\mathcal V+f(\mathcal V)\) using \eqref{eq:long}--\eqref{eq:scal}; \(B\) interchanges \(u,y\) and \(k,z\) and annihilates the last coordinate. The commutator at order two is
\[
 [\partial_s,D^2]=2(2T-1)D^2+2(DT)D .
\]
For an array \(q\) in the order of \(\mathcal V\), use the maximum of
\[
 |q_1\pm q_2|,\quad |q_3\pm q_4|,\quad 8|q_5|.
\]
These are characteristic components. In this basis the linear reaction \(f'(K(-2))\) has maximum absolute row sum at most two, and maximum diagonal entry plus absolute off-diagonal row sum at most one. Indeed the longitudinal block before changing basis is \(\operatorname{diag}(0,-1)\) with additional entry \(-4\) from \(T\) into \(u\). The transverse block is \(\operatorname{diag}(1,-2)\), and the last row is zero. In the sum and difference basis the two blocks have diagonal entries \(-1/2\) and off-diagonal entries \(1/2\) and \(3/2\), respectively. The scaled last column contributes \(1/2\) in the first block.

Let \(H_2\) be the supremum of this norm of \(D^2\mathcal V\) and let \(\delta=\sup_{I_s}|\mathcal V-K(-2)|\to0\). Uniformly on the intervals in \(\xi\),
\[
 \|D\mathcal V\|_\infty^2\le C_0\delta(H_2+\delta).
\]
Indeed a first difference toward the longer side with step \(\sqrt{\delta/(H_2+\delta)}\) has error bounded by a constant times the step times \(H_2\); the zero cases are immediate. The quadratic derivative terms from \(D^2 f\) and the commutator are therefore \(O(\delta)(H_2+\delta)\). The diagonal commutator contributes \(-2+o(1)\). At a maximizing component, retaining the sign of the diagonal reaction, we obtain
\[
 \mathcal D^+H_2\le(-1+o(1))H_2+O(\delta^2).
\]
It follows by integration that \(H_2\to0\) and then \(D\mathcal V\to0\) uniformly.

\paragraph{Step 2. A neutral derivative or exponential decay.}
Put \(w=(k,z)^{\mathsf T}\). Its exact equation is homogeneous in \(w\):
\[
 \partial_s w=B_2 Dw+
 \begin{pmatrix}2T-1-u&y\\-y&2T+u\end{pmatrix}w,
 \qquad B_2=\begin{pmatrix}0&1\\1&0\end{pmatrix}.
\]
Let \(H=\sup_{I_s}\max_\pm|D^2(k\pm z)|\) and
\(J=(k,z,Dk,Dz)(s,x)\).
Taylor's formula in \(\xi\) bounds \(\|w\|_\infty+\|Dw\|_\infty\) by \(C_0(|J|+H)\). The first two spatial derivatives of the reaction matrix tend to zero by Step 1. Denoting that matrix by $\mathsf A$, we have
\[
 (\partial_s-B_2 D)D^2w=(\mathsf A+2(2T-1)I)D^2w
 +2(D\mathsf A+(DT)I)Dw+(D^2\mathsf A)w .
\]
Thus the transverse row estimate and Taylor's bound give, for all sufficiently late times,
\begin{equation}\label{eq:top}
 \mathcal D^+ H\le-\tfrac12 H+o(1)|J|.
\end{equation}
At the fixed center, differentiating at fixed \(\theta=x\), we have
\begin{equation}\label{eq:jet}
 J'=(k+Dz,\ -2z+Dk,\ 0,\ -3Dz)^{\mathsf T}+e,\qquad
 |e|\le o(1)|J|+C_0 H .
\end{equation}
The last two entries include the order-one commutator. The omitted \(D^2z,D^2k\) are bounded by \(H\).

The four linear coordinates \(k+Dz/4,\ Dk,\ z-Dk/2,\ Dz\) have diagonal rates \(1,0,-2,-3\). Write
\[
 U=|k+Dz/4|,\qquad N=|Dk|,\qquad S=|z-Dk/2|+|Dz|+M H ,
 \qquad Q=U+N+S .
\]
For any sufficiently small \(\eta>0\), choose \(M\ge1\) large, then start sufficiently late. Equations \eqref{eq:top}--\eqref{eq:jet} give almost everywhere, with fixed \(c>0\) independent of \(\eta\),
\begin{equation}\label{eq:cones}
 U'\ge cU-\eta Q,\qquad |N'|\le\eta Q,\qquad S'\le-cS+\eta Q .
\end{equation}
Indeed \(C_0H\le C_0 Q/M\) and \(M o(1)\to0\) for fixed \(M\).

If $Q$ vanishes, \eqref{eq:top} and \eqref{eq:jet} give zero thereafter by Gronwall. Otherwise fix $d=1/64$ and take $\eta\le cd/100$ in \eqref{eq:cones}, fixing $M$ once. On $U\ge d(N+S)/2$, we have $Q\le3U/d$ and
\[
 (U-d(N+S))'\ge cU-(1+2d)\eta Q\ge cU/2,\qquad U'\ge cU/2 .
\]
By absolute continuity, entry into $U\ge d(N+S)$ would force continued growth, contrary to $Q\to0$. Now on $S\ge dN/2$ we have $Q\le6S/d$, so $S'\le-cS/2$ and $(S-dN)'\le-cS/2$. Remaining in $S\ge dN$ gives exponential decay of $Q$, and after exit reentry is impossible. The margins with $d/2$ justify both crossing arguments even at equality. In the remaining case $S\le dN$ and $U\le d(1+d)N$ eventually. Since $|k|\le U+S/4$ and $H\le S$, this implies
\begin{equation}\label{eq:neutral}
 N=|Dk(s,x)|>0,\qquad |k(s,x)|\le N/32,\qquad
 \sup_{I_s}|D^2 k|\le N/64 .
\end{equation}

\paragraph{Step 3. Counting centers with a neutral derivative.}
Group these centers by an integer $n$ after which \eqref{eq:neutral} holds for all $s\ge n$. If distinct centers $x_i$ in one group converged to a member $x$ of that group, choose $s_i$ with $\rho(s_i,x)|x_i-x|=1$. These times exist for large $i$ by continuity and growth and tend to infinity. By \eqref{eq:critical-L2-uniform-tube}, $|\xi(s_i,x_i)|\to1$, so eventually it lies in $[3/4,5/4]$. Taylor expansion about $x$ in $\xi$, with $N=|Dk(s_i,x)|$, yields
\[
 \frac{|k(s_i,x_i)|}{N}\ge\frac34-\frac1{32}-\frac{(5/4)^2}{128}>\frac23,
 \qquad \frac{|Dk(s_i,x_i)|}{N}\le1+\frac{5}{256}<2 .
\]
This contradicts \eqref{eq:neutral} at $x_i$. Each group is discrete and hence countable by second countability.

\paragraph{Step 4. Ruling out exponential transverse decay.}
In the other alternative \(w,Dw\) decay uniformly exponentially by Taylor's bound. Set
\[
 L=\sup_{I_s}\max_\pm |D(u\pm y)|,\qquad Y_*=\sup_{I_s}|y| .
\]
The constraint in \eqref{eq:scal} gives
\(\|DT\|_\infty\le o(1)Y_*+O(e^{-\gamma s})\)
for some \(\gamma>0\). For $a_\sigma=u+\sigma y$, $\sigma=\pm1$, differentiating \eqref{eq:long} gives
\[
 (\partial_s-\sigma D)Da_\sigma=(4T-1)Da_\sigma-\sigma Dy+2a_\sigma DT+D(k^2-z^2).
\] The longitudinal reaction has limiting diagonal \(-1/2\) and off-diagonal \(1/2\) in characteristic variables. Terms containing \(DT\) have bounded coefficients and \(D(k^2-z^2)\) decays exponentially. Using also the undifferentiated equation for \(y\) with zero transport speed gives
\[
 \mathcal D^+ L\le(-1+o(1))L+o(1)Y_*+O(e^{-\gamma s}),\qquad
 \mathcal D^+Y_*\le(-1+o(1))Y_*+L .
\]
Thus \(L+Y_*/4\) decays exponentially. At the center,
\(u_s=2Tu+O(e^{-\gamma' s})\) for some \(\gamma'>0\).
Integrate backwards from \(t>s\) with factor \(\exp(-2\int_s^t T)\le1\) on the terminal value and the analogous factor in the integral. Letting \(t\to\infty\) and using \(u(t,x)\to-2\) gives
\[
 |u(s,x)|\le2+O(e^{-\gamma' s}),\qquad W(s,x)\le1+O(e^{-\gamma''s})
\]
for a possibly smaller positive exponent. Hence \((\log T)_s=2(1+T-W)\ge-O(e^{-\gamma''s})\). Its negative part is integrable, contradicting \(T>0\) and \(T(s,x)\to0\). Only the countable alternative remains.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:ae}]
Theorem~\ref{thm:critical-L2-tube} gives the hypotheses of Proposition~\ref{prop:count} at almost every point of \(F_*\), including \(\rho(s,x)\to\infty\) by Step 1 of its proof. Thus \(F_*\) is null. By Theorem~\ref{thm:critical-potential-transport} both directional finite-action sets are null. Theorem~\ref{thm:individual} gives the assertion about strength. For each sign the divergence set is
\[
 \bigcap_{n=1}^\infty\bigcup_{j=1}^\infty\{a:Q_\epsilon(j,a)>n\},
\]
a \(G_\delta\) by finite-time continuity. Intersect the two full-measure sets. Their intersection is dense because every nonempty open arc has positive measure. A change of finite initial slice acts by a smooth circle diffeomorphism for each sign and adds or removes only a finite integral. This proves the result on every such slice.
\end{proof}

\paragraph{Scope.}
The countability argument concerns centers with uniform convergence on a shrinking interval. The passage from a finite integral to that convergence loses a null set. In particular no countability conclusion for weak rays follows from this proof. The behavior of nonhorizontal screen Jacobi areas remains outside the argument.

\Needspace{13\baselineskip}
\section*{Funding}
This work was supported by the National Natural Science Foundation of China (grant number 12571003).

\section*{AI use declaration}
The author used ChatGPT (OpenAI) for literature searches, comparison with prior work, development and revision of the proofs, construction of examples, and preparation of the text and \LaTeX{} source. SymPy was used to check algebraic, curvature and transport identities. The proofs do not depend on the computational output. The author takes responsibility for the contents of this preprint.

\end{document}